\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor,tikz}
\usepackage[unicode,bookmarksnumbered]{hyperref}
\definecolor{ink}{HTML}{142F43}
\definecolor{teal}{HTML}{00665E}
\definecolor{muted}{HTML}{496378}
\definecolor{c0}{HTML}{007975}
\definecolor{c1}{HTML}{C2550D}
\definecolor{c2}{HTML}{C92551}
\definecolor{c3}{HTML}{174DC3}
\definecolor{c4}{HTML}{8450B0}
\definecolor{c5}{HTML}{4B7624}
\definecolor{c6}{HTML}{9E6F00}
\hypersetup{colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,
 pdftitle={A rainbow triangle and four-cycle sharing one vertex in balanced seven-colourings},
 pdfauthor={Kiwon Choi},pdfsubject={A seven-edge case of the balanced rainbow problem},
 pdfkeywords={rainbow subgraphs, balanced edge-colourings, Erdos problem 811, integer certificates}}
\makeatletter
\newcommand{\ps@opening}{%
  \let\@oddhead\@empty
  \def\@oddfoot{{\footnotesize\sffamily\color{muted}Extremal graph theory\quad / \quad Balanced edge-colourings}%
    \hfil{\sffamily\bfseries\color{ink}\thepage}}}
\newcommand{\ps@rainbow}{%
  \ps@opening
  \def\@oddhead{\vbox{\hbox to \textwidth{%
    {\small\sffamily\color{ink}Nearly balanced seven-colourings}\hfil
    {\footnotesize\sffamily\color{teal}K. CHOI\quad / \quad 30 DEC 2026}}%
    \vskip 3pt\hrule height .35pt}}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname\hspace{.7em}}
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {-2ex plus -.3ex}{1.2ex}{\normalfont\sffamily\bfseries\Large\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {-1.9ex plus -.4ex}{.8ex}{\normalfont\sffamily\bfseries\large\color{teal}}}
\makeatother
\newtheoremstyle{prop}{7pt}{7pt}{\itshape}{}{\sffamily\bfseries\color{teal}}{.}{.5em}{}
\theoremstyle{prop}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\caseof}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\pg}[1]{\clearpage\section{#1}}
\newcommand{\Pals}{\mathcal{P}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\e}[1]{10^{-#1}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{opening}
\noindent{\sffamily\bfseries\small\color{teal}EXTREMAL GRAPH THEORY\quad / \quad RESEARCH NOTE
\hfill 30 DECEMBER 2026}\par
\vspace{2pt}\noindent{\color{teal}\rule{\linewidth}{1.3pt}}\par\vspace{7pt}
\noindent{\sffamily\bfseries\fontsize{21}{24}\selectfont\color{ink}
A rainbow triangle and four-cycle sharing\\
one vertex in balanced seven-colourings\par}
\medskip
\noindent{\sffamily\color{teal}Contributed by Kiwon Choi}\par
\medskip
\noindent\textbf{Abstract.}
Let $H$ be the union of a triangle and a four-cycle meeting in exactly one vertex. We prove that every sufficiently large completely balanced seven-colouring of a complete graph contains a rainbow copy of $H$. More precisely, for $n\ge 10^{150}$, minimum degree at least $(1-10^{-150})n/7$ in each colour forces at least $10^{-500}n^6$ labelled copies. An integer certificate restricts the frequent colour triples of rainbow triangles through a vertex to two possible forms. A counting argument rules out one form on a large set of vertices. The other forces a common missing colour and ultimately a proper six-edge-colouring of $K_7$, which is impossible.

\section{The seven-edge graph}
A subgraph is rainbow if its edges have pairwise distinct colours.
Erd\H{o}s and Tuza~\cite{ET} asked which graphs with $m$ edges are
forced as rainbow subgraphs in large complete graphs with $m$ colours
and equal colour-degrees at every vertex. We study the graph $H$
with cycles $xuvx$ and $xyzwx$. The two cycles share only $x$.

\begin{center}
\begin{tikzpicture}[x=1.24cm,y=1cm]
\coordinate (X) at (0,0);
\coordinate (U) at (-1.75,.84);
\coordinate (V) at (-1.75,-.84);
\coordinate (Y) at (1.45,.84);
\coordinate (Z) at (2.90,0);
\coordinate (W) at (1.45,-.84);
\foreach \a/\b/\i/\where in {X/U/0/above,U/V/1/left,V/X/2/below,X/Y/3/above,Y/Z/4/above,Z/W/5/below,W/X/6/below}
  \draw[line width=1.8pt,color=c\i] (\a) -- node[midway,\where,font=\sffamily\small\bfseries]{\i} (\b);
\foreach \a/\name/\where in {U/u/left,V/v/left,X/x/above,Y/y/above,Z/z/right,W/w/below}
  \fill[ink] (\a) circle(2.2pt) node[\where,text=ink,inner sep=5pt] {$\name$};
\end{tikzpicture}\par
{\small\color{muted}\textbf{Figure 1.} One labelling of $H$. The numbers denote the seven colours.}
\end{center}

\begin{thm}\label{thm:main}
Let $n\ge 10^{150}$ and $d=n/7$. In a seven-colouring of $E(K_n)$,
suppose every vertex has degree at least $(1-\e{150})d$ in each colour.
Then at least $\e{500}n^6$ ordered sextuples $(x,u,v,y,z,w)$ of distinct
vertices give a rainbow copy of $H$.
\end{thm}

We impose no condition on the other eight edges of the six vertices.
In particular the chord $xz$ can have any colour. The constants keep the
error estimates explicit and have not been optimized.

\begin{cor}\label{cor:balanced}
For $n=7t+1\ge10^{150}$, every completely balanced seven-colouring
of $K_n$ contains a rainbow $H$.
\end{cor}
Indeed, each colour-degree is $t=(1-1/n)d$, as required.
This answers the case of $H$ in Erd\H{o}s Problem~\#811~\cite{problem}.

\caseof{Proof outline}
The obstruction to joining the cycles is local. A four-cycle through
$x$ excludes a complementary triple at the same vertex if both patterns
are frequent. Sections~2--4 certify a dichotomy for these triples.
Sections~5--6 derive its hypotheses from the colouring, and
Sections~7--9 turn the dichotomy into a contradiction.

\pg{The local alternative}\label{sec:local}
\subsection*{Context and the colour threshold}
Axenovich and Clemen~\cite{AC} give clique examples showing that an
affirmative answer to the balanced problem cannot hold for all graphs.
The seven-edge census of \texttt{6l5uar}~\cite{census} lists
\file{Core6_222224} among its open cases at the cited revision.
The degree sequence identifies $H$ uniquely. Deleting the vertex of
degree four leaves the degree sequence $2,1,1,1,1$, hence a path on
three vertices and a separate edge. The four neighbours of the deleted
vertex are exactly the four endpoints. The disjoint graph $K_3\sqcup C_4$
in the census has seven vertices. For another related problem, OpenAI
Codex and Davis~\cite{CD} study two disjoint triangles in six colours.

Following Wang and Yue~\cite{Wang}, let $k(G)$ be the least $r$ for which
there is some $\varepsilon>0$ such that every sufficiently large $K_n$
with minimum degree at least $(1-\varepsilon)n/r$ in each of $r$
colours contains a rainbow $G$. Theorem~\ref{thm:main} gives
\[
                           k(H)=7.
\]
Indeed, fewer than seven colours cannot distinguish the edges of $H$.
For each $r<7$ the hypothesis is nonvacuous for arbitrarily large $n$.
On $\mathbb Z/(2rt+1)\mathbb Z$, group the $rt$ nonzero difference
pairs $\{\pm j\}$ into $r$ classes of size $t$. Colour an edge by the
class of its difference. Each colour-degree is $2t=(n-1)/r$.

\subsection*{A finite statement about triples}
Fix $C=\{0,\ldots,6\}$. A family $\Pals\subseteq\binom C3$ will record
frequent colour triples of rainbow triangles through $x$. For a colour
$c$ and a permutation $p$ of $C$ define
\begin{align*}
 E(p)&=\bigl\{\{g,p(g)\}:g\ne p(g)\bigr\},\\
 R(c,p)&=\bigl\{\{c\}\cup e:e\in E(p),\ c\notin e\bigr\},\\
 F(p)&=\bigl\{C\setminus(e\cup e'):e,e'\in E(p),\ e\cap e'=\varnothing\bigr\}.
\end{align*}
Call $(c,p)$ admissible if $R(c,p)\subseteq\Pals$ and
$F(p)\cap\Pals=\varnothing$. Here $c$ will be the colour of $xz$.
Two disjoint edges of $E(p)$ supply four distinct colours for the
four-cycle. Its complementary triple would complete $H$ at $x$.

For nonnegative weights $\lambda_{c,p}$ supported on admissible pairs set
\[
 L_{cgh}=\sum_{p:\,p(g)=h}\lambda_{c,p},
 \qquad m=\sum_{c,p}\lambda_{c,p}\1_{p(c)=c}.
\]
\begin{lem}[Local alternative]\label{lem:local}
If $|L_{cgh}-L_{gch}|\le\e{79}$ for all $c,g,h$ and $m\ge\e{56}$,
then at least one of the following holds.
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\topsep}{2pt}
\item[\textup{(A)}] Some colour belongs to no member of $\Pals$.
\item[\textup{(B)}] Some pair $P\subset C$ meets every member of $\Pals$ in exactly one colour.
\end{enumerate}
\end{lem}

\pg{Reduction to eight cases}\label{sec:cases}
We prove Lemma~\ref{lem:local} in this section and the next.
Assume that both (A) and (B) fail. We first fix some of the membership
decisions for $\Pals$ by permuting the colours.

\subsection*{Selecting a marked permutation}
Record the length of the cycle containing the marked colour $c$ first
and the other cycle lengths in increasing order. Every admissible pair
satisfies $R(c,p)\cap F(p)=\varnothing$. Enumerating the $7\cdot7!$
marked permutations with this test gives just three possible types with
no fixed points, in the first three rows below. When $c$ is the unique
fixed point, only the last row occurs. The checker verifies these
statements independently of the certificate.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Marked type & $p(0)\,\cdots\,p(6)$ with $c=0$ & Types retained in the test\\
\midrule
$(4,3)$ & $6\ 5\ 4\ 2\ 3\ 0\ 1$ & All\\
$(2,5)$ & $6\ 5\ 4\ 2\ 1\ 3\ 0$ & All except $(4,3)$\\
$(2,2,3)$ & $6\ 5\ 4\ 2\ 3\ 1\ 0$ & All except $(4,3)$ and $(2,5)$\\
$(1,3,3)$ & $0\ 6\ 5\ 2\ 1\ 3\ 4$ & All with exactly one fixed point\\
\bottomrule
\end{tabular}
\end{center}

If a derangement occurs with positive weight, take the first such type
in the table. Otherwise, writing $f(p)$ for the number of fixed points,
\[
 0\le \sum_{c,p}\lambda_{c,p}(f(p)-1)
   =\sum_{c,g}(L_{cgg}-L_{gcg})\le 49\cdot\e{79}.
\]
The second sum of $L$-entries counts every weight once, since each
permutation has a unique preimage of the mark. Discard all terms with
$f(p)\ge2$, losing at most $5\cdot\e{78}$ in total. As $m\ge\e{56}$,
some positive term still fixes its mark, so the last row applies.
In \emph{every} row, the remaining weights have fixed-mark mass at least
$\e{57}$ and symmetry error at most $\e{76}$. Relabel their colours
simultaneously to take the chosen marked pair to the representative.
This is possible by matching equal-length cycles, starting at the marks.

\subsection*{The five subcases for type \texorpdfstring{$(2,5)$}{(2,5)}}
In each row, $\Pals$ must include $R$ and avoid $F$ of its representative.
For the second row put $Q=(1\,5\,3\,2\,4)$. Then $R$ consists of $0$
adjoined to an edge of $Q$. The triples in $F$ are $06i$ for $i$ on $Q$
and the complements in $Q$ of its edges. We write $012$ for $\{0,1,2\}$.

Failure of (A) gives a triple containing $6$. It consists of $6$ and
two vertices of $Q$. If they are adjacent, a symmetry of $Q$ gives
$146$. Similarly, $0$ with any diagonal gives $012$. Otherwise we can
normalize the triple containing $6$ to $126$. As (B) fails for
$\{0,6\}$, a triple lies entirely in $Q$. It is the complement of a
diagonal. Reflection fixing $\{1,2\}$ setwise exchanges $1,2$ and
$3,5$, leaving the possibilities $123,134,345$ up to symmetry.
Up to relabelling, $\Pals$ therefore contains one of the following sets.
\[
 \{012\},\quad\{146\},\quad\{123,126\},\quad
 \{126,134\},\quad\{126,345\}.
\]
All these symmetries preserve $R,F$ and the type restrictions.
The other three rows need no extra conditions.

\pg{An integer certificate for the local alternative}\label{sec:cert}
Each of the eight cases starts with a list of required and forbidden
triples and the type restriction from Section~\ref{sec:cases}. Keep every
marked permutation compatible with those decisions. At an internal
node, test membership of a triple $T$ in $\Pals$.
\begin{itemize}\setlength{\itemsep}{1pt}
\item If $T$ is present, delete the pairs for which $T\in F(p)$.
\item If $T$ is absent, delete the pairs for which $T\in R(c,p)$.
\end{itemize}
For the true family $\Pals$ both rules preserve all pairs still carrying
positive weight along its path. A leaf may still allow extra pairs.

\subsection*{The inequality at a leaf}
The certificate supplies $147=\binom72\cdot7$ integers $b_{cgh}$
indexed by $c<g$ and $h\in C$. Extend them by $b_{gch}=-b_{cgh}$
and $b_{cch}=0$. The program verifies $\abs{b_{cgh}}\le10^5$ and,
for every pair remaining at the leaf,
\begin{equation}\label{eq:score}
                      \sum_{g\in C} b_{cg,p(g)}\ \ge\ \1_{p(c)=c}.
\end{equation}
With primes denoting the weights and quantities after the possible
discard in Section~\ref{sec:cases}, multiplication by $\lambda'_{c,p}$
and summation yield the contradiction
\begin{align*}
 \e{57}\le m' &\le \sum_{c<g}\sum_{h\in C} b_{cgh}(L'_{cgh}-L'_{gch})\\
             &\le 147\cdot10^5\cdot\e{76}<\e{57}.
\end{align*}
This proves Lemma~\ref{lem:local} subject only to the finite checks
specified here and in Section~\ref{sec:files}.

\subsection*{Why the orientation check works}
For fixed $c$, group the permutations by their undirected cycles,
including fixed points and transpositions. All members of a group have
the same $R$, $F$, marked type and right side in~\eqref{eq:score}.
Their scores can be minimized one cycle at a time.

Indeed, on a cycle of length at least three, row $g$ can take column
$p(g)$ or $p^{-1}(g)$. Switching to the second choice displaces
$p^{-2}(g)$ and forces that row to switch too. This is the binary
exact-cover argument of~\cite[Lemma 3.2]{switch}. An odd cycle therefore
switches as a whole. An even cycle has two alternating blocks.
Switching just one block gives separate transpositions, changing the
undirected cycle. Within the group the two blocks must switch together.

Thus a cycle $v_0,\ldots,v_{\ell-1}$ contributes the smaller of
\[
 \sum_{j=0}^{\ell-1} b_{c v_j v_{j+1}}
 \quad\text{and}\quad
 \sum_{j=0}^{\ell-1} b_{c v_j v_{j-1}},
\]
with subscripts on $v$ read modulo $\ell$. For $\ell=1,2$ the sums
coincide. The program also evaluates~\eqref{eq:score} directly on
\emph{every} surviving orientation and checks that the minimum agrees.

\pg{Triangles through a typical vertex}\label{sec:typical}
Assume Theorem~\ref{thm:main} fails. Write $V=V(K_n)$ and let
$\chi(ab)$ denote the colour of $ab$. Set
$A_i(x)=\{z:\chi(xz)=i\}$, excluding $x$ itself. The lower degree
bound, summed over the other six colours, also gives an upper bound.
In particular
\[
 \left|\frac{|A_i(x)|}{d}-1\right|\le\e{148},
 \qquad d=n/7,\quad 1/d\le7\cdot\e{150}.
\]
Fix $x$ and abbreviate $A_i(x)$ to $A_i$. Count ordered pairs by
\[
 M_{ijh}=d^{-2}\#\{(z,y)\in A_i\times A_j:z\ne y,\ \chi(zy)=h\}.
\]
We have $M_{ijh}=M_{jih}$. Both $\sum_hM_{ijh}$ and $\sum_jM_{ijh}$
are within $\e{145}$ of one. For the former, subtract the diagonal
from $A_i\times A_j$. For the latter, sum the colour-$h$ degrees over
$z\in A_i$, subtracting the edge to $x$ when $h=i$.
In both cases the relative error is bounded by
$(1+\e{148})(\e{148}+1/d)+\e{148}<\e{145}$.

\subsection*{Good roots}
Call $x$ good if fewer than $\e{280}d^5$ rainbow copies start at $x$
and at least $\e{54}d^2$ monochromatic triangles contain $x$.
Triangles are counted without ordering their other two vertices.
Fewer than $7^5\cdot\e{220}n$ vertices violate the first condition by our
assumption on the total number of copies.

Let $B$ be the set violating the second condition. Suppose
$|B|\ge\e{16}n$. Every set of $10^5$ vertices contains a monochromatic
triangle. Indeed the bounds $r_1=3$ and $r_s=s(r_{s-1}-1)+2$ give
$r_7=13701$ by looking at the most frequent colour at one vertex
and applying induction in its neighbourhood if that colour is absent
there. Counting subsets of $B$ of size $10^5$ through their triangles
gives at least
\[
   \binom{|B|}{3}\bigg/\binom{10^5}{3}
       \ \ge\ \frac{|B|^3}{2\cdot10^{15}}
       \ >\ |B|\e{54}d^2
\]
monochromatic triangles, impossible by the definition of $B$.
Thus fewer than $2\cdot\e{16}n$ vertices are not good.

\subsection*{Two views of an edge}
For a good $x$, put $\tau=\e{90}$. Let $\Pals_x$ consist of the
colour triples occurring on at least $\tau d^2$ rainbow triangles
through $x$. At most $35\tau d^2$ rainbow triangles through $x$
have a triple outside $\Pals_x$. For $z\in A_c$ put
\[
 B^z_{gh}=d^{-1}\#\{y\notin\{x,z\}:\chi(xy)=g,\ \chi(zy)=h\}.
\]
Each row and column sum differs from one by at most $\e{147}$.
Divide by $1+\e{147}$, then fill the row and column deficits $r_g,s_h$
by adding $r_gs_h/D$ to entry $(g,h)$, where $D$ is their common
total. If $D=0$ add nothing. Each deficit is at most $2\cdot\e{147}$,
so the resulting doubly stochastic matrix $Q^z$ differs from $B^z$
by at most $\e{145}$ in each entry.

\pg{From four-cycles to forbidden triples}\label{sec:admiss}
The two views of each edge give permutation weights. We show that
the weights can be made admissible without losing the two bounds of
Lemma~\ref{lem:local}. The role of the common vertex is crucial here.
We count both cycles through the same good root $x$.

\subsection*{The weights}
Write $Q^z$ as a convex combination of permutation matrices,
\[
 Q^z_{gh}=\sum_{p:\,p(g)=h}a_{z,p},
 \qquad a_{z,p}\ge0,\qquad \sum_p a_{z,p}=1.
\]
For completeness, in a nonnegative matrix with all row and column
sums equal to a common positive number, any $s$ rows meet at least
$s$ columns in the support, by counting their mass. Hall's theorem
gives a positive permutation diagonal. Subtract its minimum entry
along that diagonal. The margins remain equal and at least one
positive entry disappears, so iteration proves the decomposition.

Set $\lambda^0_{c,p}=d^{-1}\sum_{z\in A_c}a_{z,p}$. Then
\[
 L^0_{cgh}=d^{-1}\sum_{z\in A_c}Q^z_{gh},\qquad
 \abs{L^0_{cgh}-M_{cgh}}\le\e{143}.
\]
In particular $\sum_c L^0_{ccc}$ is within $\e{141}$ of twice the
number of monochromatic triangles through $x$ divided by $d^2$.
Drop all weights smaller than $2\tau$, losing at most
$7\cdot 7!\cdot 2\tau<\e{85}$. Fix a remaining pair $(c,p)$.

\caseof{Required triples}
For distinct $c,g,p(g)$ the number of triangles through $x$ in those
colours is at least $M_{cg,p(g)}d^2\ge(2\tau-\e{143})d^2$.
There is no double counting since the neighbours in $A_c$ and $A_g$
are distinguished. Hence $R(c,p)\subseteq\Pals_x$.

\caseof{Forbidden triples}
Take four distinct colours $g,p(g),h,p(h)$. For $z\in A_c$ count choices of
$y,w\notin\{x,z\}$ with
\[
 (\chi(xy),\chi(zy))=(g,p(g)),\qquad
 (\chi(xw),\chi(zw))=(h,p(h)).
\]
The candidate sets are disjoint and each has size at least $d b_z$
where $b_z=\max(0,a_{z,p}-\e{145})$. Since $\sum_{z\in A_c}b_z\ge\tau d$
by $\lambda^0_{c,p}\ge2\tau$ and $|A_c|\le2d$,
Cauchy--Schwarz gives at least
$d^2\sum_{z\in A_c}b_z^2\ge\tau^2d^3/2$ ordered choices of $(y,z,w)$.

If the complementary triple were in $\Pals_x$, each choice would
admit at least $\tau d^2-3n\ge\tau d^2/2$ triangles avoiding $y,z,w$.
Taking one ordering of each such triangle gives at least
$\tau^3d^5/4>\e{280}d^5$ distinct labelled copies starting at $x$.
This is impossible, so $F(p)\cap\Pals_x=\varnothing$.

Thus the remaining weights are admissible with symmetry error at most
$2(\e{143}+\e{85})<\e{79}$ and $m\ge2\cdot\e{54}-\e{141}-\e{85}>\e{56}$.
Apply Lemma~\ref{lem:local}, assigning type (A) whenever possible and
type (B) to the other good vertices.

\pg{Few roots can have type (B)}\label{sec:B}
Suppose at least $\e{15}n$ vertices have type (B). There are $21$
possible pairs, so a set $X$ of at least $\e{17}n$ such vertices
uses the same pair $P$. Write $U=C\setminus P$ and, at every vertex
$v$, put $W_v=\bigcup_{i\in P} A_i(v)$.

\subsection*{Counting between the five other colours}
Fix $x\in X$. For $i,j\in U$, $i\ne j$, the total size of the
ordered products $A_i\times A_j$, divided by $d^2$, is within
$\e{143}$ of $20$. The joining edges must have colour $i$, $j$ or
a member of $P$, with at most $70\tau d^2$ exceptions in total.
Indeed every exception gives a rainbow triangle with a triple
disjoint from $P$, hence outside $\Pals_x$, and each triangle has two
orders. The corresponding upper bounds are
\begin{align*}
 \sum_{\substack{i,j\in U\\i\ne j}}(M_{iji}+M_{ijj})
 &\le 2\sum_{i\in U,\,j\in C}M_{iji}\le10+\e{143},\\
 \sum_{\substack{i,j\in U\\i\ne j}}\sum_{h\in P}M_{ijh}
 &\le\sum_{i\in U,\,j\in C}\sum_{h\in P}M_{ijh}\le10+\e{143}.
\end{align*}
The first line uses symmetry. The combined slack is at most
$3\cdot\e{143}+70\tau<\e{85}$. In particular the omitted terms satisfy
\[
 \sum_{i\in U,\,j\in P}\left(M_{iji}+\sum_{h\in P}M_{ijh}\right)<\e{85}.
\]
Hence for $y\in W_x$ and $w\notin W_x\cup\{x\}$, apart from at most
$\e{85}d^2$ pairs, we have
\begin{equation}\label{eq:cross}
             \chi(yw)\notin P,\qquad \chi(yw)\ne\chi(xw).
\end{equation}

\subsection*{Two incompatible counts}
The first part of~\eqref{eq:cross} gives
$\sum_{y\in W_x}|W_y\setminus W_x|\le\e{85}d^2+n$, allowing $w=x$.
Apart from $\e{42}n$ vertices $y\in W_x$, we have
$|W_y\setminus W_x|\le\e{41}n$ and hence
$|W_y\triangle W_x|\le\e{40}n$, since every $|W_v|$ differs from $2d$
by at most $2\cdot\e{148}d$. Averaging these pairs $(x,y)$ over $y$
gives one $y$ and $D\subseteq X\cap W_y$ of size at least $\e{18}n$
such that $|W_x\triangle W_y|\le\e{40}n$ for every $x\in D$.

Put $Z=V\setminus W_y$. For each $x\in D$, at most $\e{39}n^2$ pairs
$(x',w)\in(D\setminus\{x\})\times Z$ satisfy
$\chi(x'w)=\chi(xw)$. Indeed the symmetric difference costs at most
$2\cdot\e{40}n^2$ pairs, and the rest are exceptions to~\eqref{eq:cross}. To see this, remove pairs with
$x'\in W_y\setminus W_x$ or $w\in W_x\setminus W_y$.
Then $x'\in W_x$ and $w\notin W_x\cup\{x\}$, since $D\cap Z=\varnothing$.
Conversely, each $w\in Z$ partitions $D$ into seven colour classes,
giving at least $|D|^2/7-|D|$ equal-colour ordered pairs. Thus
\[
 |Z|(|D|^2/7-|D|)\le\e{39}n^2|D|,
\]
which contradicts $|Z|>n/2$ and $|D|\ge\e{18}n$.

\pg{One missing colour on almost all vertices}\label{sec:A}
Let $X_0$ be the type (A) vertices. We have
$|X_0|\ge(1-2\cdot\e{15})n$. Assign each $x\in X_0$ any colour
$k_x$ absent from its family $\Pals_x$. Thus at most $35\tau d^2$
rainbow triangles through $x$ use $k_x$.

\subsection*{The local budget}
Fix $x$ and write $k=k_x$. For $i\ne k$, nearly every edge between
$A_i$ and $A_k$ has colour $i$ or $k$. In particular
\[
 M_{iki}+M_{ikk}\ge1-\e{86},\qquad
 \sum_{i\ne k}M_{ikk}\le1+\e{145},
\]
where the second inequality uses $M_{ikk}=M_{kik}$.
Subtract $M_{iki}$ from $\sum_jM_{iji}\le1+\e{145}$, sum over
$i\ne k$ and use symmetry to obtain
\begin{equation}\label{eq:budget}
 \sum_{\substack{i,j\ne k\\i\ne j}}M_{iji}
 =\sum_{\substack{i,j\ne k\\i\ne j}}M_{ijj}
 \le1+\e{84}.
\end{equation}
The bound follows since the error is at most $6\cdot\e{86}+7\cdot\e{145}$.

\subsection*{Comparing the assignments}
Count ordered triples $(y,x,z)$ in which $y\in X_0$ and $yxz$ is
a rainbow triangle using $k_y$. There are at most $70\tau nd^2$.
Delete at most $\e{40}n$ vertices from $X_0$ so that for every remaining
$x$ at most $\e{40}d^2$ pairs $(y,z)$ are counted. Call the result $X_1$.

Fix $x\in X_1$. Consider $y\in X_1$ with $k_y\ne k_x$ and
$i=\chi(xy)\ne k_x$. If $k_y\ne i$, choose $j=k_y$.
If $k_y=i$, choose any $j\notin\{i,k_x\}$. In both cases every
$z\in A_j(x)$ gives a triangle using $k_y$. Except for the counted
pairs, $\chi(yz)$ must therefore be $i$ or $j$. Since $i,j$ are distinct and both differ from $k_x$, each
nonexceptional ordered pair $(y,z)$ contributes to one of the two
sums in~\eqref{eq:budget}. The choice of $j$ was made once for each
$y$, so no pair is counted twice. If there are $s$ such vertices $y$,
we get
\[
 s(1-\e{148})d\le(2+2\cdot\e{84}+\e{40})d^2,\qquad s<2.01d.
\]
Including the edges $xy$ of colour $k_x$ leaves fewer than $3.02d$
vertices in $X_1$ with a different assignment from $x$.
Every colour assigned on $X_1$ thus occurs at more than
$|X_1|-3.02d>n/2$ vertices. There is just one such colour $k$.
Write $V'=X_1$, so $|V'|\ge(1-\e{13})n$.

\subsection*{Retaining edges of colour \texorpdfstring{$k$}{k}}
On $V'$ form $J$ from the colour-$k$ edges in at most $\e{36}d$
rainbow triangles, counted in the full graph. At each $x\in V'$ the
test removes at most $35\tau d^2/(\e{36}d)$ edges since each rainbow
triangle uses colour $k$ at most once. At most $7\cdot\e{13}d$ edges are lost to vertices outside $V'$.
Adding these losses to the original degree error gives
\[
    \e{148}+7\cdot\e{13}+35\tau/\e{36}<\e{10}.
\]
Consequently, for every $x\in V'$,
\begin{equation}\label{eq:degree}
              (1-\e{10})d\le\deg_J(x)\le(1+\e{10})d .
\end{equation}

\pg{Seven components and a parity contradiction}\label{sec:end}
Write $K_x=A_k(x)$ in the \emph{full} graph. If $xz\in E(J)$, then
$\chi(xw)=\chi(zw)$ for every $w\notin K_x\cup K_z$ except at most
$\e{36}d$ vertices. Each disagreement makes $xzw$ rainbow.

\subsection*{Closed balls of radius two}
Suppose $x,z,y$ is a path in $J$ with $y\notin K_x$, and put
$i=\chi(xy)\ne k$. At least $(4-3\cdot\e{148})d$ vertices lie outside
$K_x\cup K_z\cup K_y$. Apart from at most $2\cdot\e{36}d$ of them,
\[
                  \chi(xw)=\chi(zw)=\chi(yw).
\]
Even after excluding $A_i(x)$, at least $2.99d$ vertices $w$ remain.
For each one, $j=\chi(xw)$ lies outside $\{i,k\}$ and $\chi(yw)=j$.
The pair $(y,w)$ contributes to the second sum in~\eqref{eq:budget}.
Choosing just one such path for each $y$ bounds the number of these
$y$ by $(1+\e{84})d/2.99$. Thus the closed ball in $J$ satisfies
\begin{equation}\label{eq:ball}
       |B_2(x)|\le 1+|K_x|+(1+\e{84})d/2.99<1.34d.
\end{equation}

\subsection*{Diameter at most two}
For vertices at distance one or two, both neighbourhoods lie in
one closed ball of radius two, centred at an endpoint or the midpoint,
respectively. By~\eqref{eq:degree} and~\eqref{eq:ball} they share more
than $0.65d$ neighbours. On a shortest path $a,b,c,e$ of length three,
the sets $N_J(a)\cap N_J(c)$ and $N_J(e)\cap N_J(c)$ each occupy
more than half of $N_J(c)$. Their intersection shortens the path.
Hence each component has diameter at most two and size in
$[(1-\e{10})d,1.34d)$.

\subsection*{Colours between components}
For $x$ in a component $D$, at most $\e{9}d$ original colour-$k$
neighbours lie outside $D$, by~\eqref{eq:degree}. For $x,x'\in D$
follow a path of length at most two. Outside $D$ we have
$\chi(xw)=\chi(x'w)$ with fewer than $4\cdot\e{9}d$ exceptions, counting
external colour-$k$ neighbours at up to three vertices and disagreements
on up to two edges.

For distinct components $D,E$, choose $x,x'$ uniformly from $D$ and
$w,w'$ uniformly from $E$, all independently. Comparing $xw$ and
$x'w'$ via $x'w$, their colours differ with probability below $\e{7}$.
Thus the colour proportions $q_i$ between $D$ and $E$ satisfy
$\max_i q_i\ge\sum_i q_i^2>1-\e{7}$. The dominant colour has proportion
above $0.999$ and cannot be $k$.

There are at least two components by the size bounds. Counting dominant
edges gives $0.999|D||E|\le(1+\e{148})d|D|$, so every component has
size between $0.99d$ and $1.01d$. Since together they cover between
$(1-\e{13})7d$ and $7d$ vertices, there are exactly seven.
Colour each edge of the complete graph on these seven components
by the dominant colour of the corresponding pair. If two edges at
$D$ had the same colour, its average degree from $D$ into those two
components would be at least $2\cdot0.999\cdot0.99d$, exceeding
$(1+\e{148})d$. So each of the six colours other than $k$ appears
exactly once at every component. Each would give a perfect matching
on seven vertices.
This parity contradiction proves Theorem~\ref{thm:main}.\hfill$\square$

\pg{Reproducing the finite proof}\label{sec:files}
The \href{https://github.com/ckw1140/pancake/tree/main/erdos-811}{companion directory}
contains the certificate and both checkers. From that directory run the following with Python
3.10 or later. Both commands use only the standard library.
\begin{verbatim}
python3 -I -B verify_811_c3_c4.py
python3 -I -B check_bounds.py
\end{verbatim}
Compare the concatenated output with \file{checked.txt}.
The first command verifies Lemma~\ref{lem:local}. The second checks
the numerical margins of the proof with rational arithmetic.
The deductions about large graphs in Sections~\ref{sec:typical}--\ref{sec:end}
are proved in the text.

\begin{center}
\small
\begin{tabular}{@{}lr@{\qquad}lr@{}}
\toprule
Enumeration & Count & Certificate & Count\\
\midrule
Marked permutations & 35,280 & Trees & 8\\
$R\cap F=\varnothing$ & 24,255 & Leaves & 1,194\\
Orientation groups & 11,977 & Group inequalities & 1,250,077\\
Witness pairs for $(2,5)$ & 150 & Individual inequalities & 1,944,244\\
Symmetries of $Q$ & 10 & Maximum $|b_{cgh}|$ & 97,633\\
\bottomrule
\end{tabular}
\end{center}

\caseof{Reading the certificate}
The eight trees in \file{cert_811_c3_c4.json} follow the table in
Section~\ref{sec:cases}, expanding the second row in the displayed order.
The leaf counts are $34,33,72,73,57,73,793,59$.
An internal node is a list of the triple index, the inclusion subtree
and the exclusion subtree. The 35 triples have zero-based lexicographic
indices. A leaf lists $b_{cgh}$ in lexicographic order on $(c,g,h)$ with
$c<g$. The optional \file{generate.py} uses NumPy and SciPy to search
for certificates. No floating-point output enters the verification.

\caseof{Provenance}
The original certificate was unavailable. We reconstructed it from
the finite lemma. The table reports the counts for the
\href{https://github.com/ckw1140/pancake/blob/main/erdos-811/cert_811_c3_c4.json}{distributed certificate}.
AI tools assisted with the proof, computation and writing.
The proof awaits independent review. We make no priority claim.

\end{document}